\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153549}
\definecolor{accent}{HTML}{126B72}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Torsion specialisations of Hernandez's elliptic section},
  pdfauthor={Daniel Cahill; AI-assisted mathematical research}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Opoint}{\mathcal O}
\title{\color{ink}\Large\bfseries Torsion specialisations of Hernandez's elliptic section\\[3pt]
  \large An elementary denominator-growth proof and Lean 4 verification}
\author{Daniel Cahill\\[-1pt]\small AI-assisted mathematical research}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Hernandez considered the rational point $P_a=(-a^2,2a)$ on
$E_a:y^2=x(x+a^2-2)(x+a^2+2)$ and reported an unproved assertion that the
only integral parameters for which $P_a$ is torsion are $0,\pm1$.
We prove the assertion for every $a\in\Z$, obtaining exact orders
$2$ at zero, $4$ at $\pm1$, and infinite order otherwise.
The proof starts from an exact duplication formula and shows that
$x(4P_a)$ has odd numerator and nonzero even denominator for every
nonexceptional integral parameter. Successive doubling strictly increases
the divisibility of the denominator in a suitable unreduced representation,
which produces an infinite sequence of distinct points. This avoids
specialisation theorems and finite-height searches. The full integer
assertion has been checked in Lean 4 using Mathlib's actual elliptic-curve
point group.
\end{abstract}

\section{The original assertion}
In the course of studying a family of genus-three hyperelliptic curves,
Hernandez~\cite[Section 4]{hernandez} considers the elliptic curve
\begin{equation}\label{eq:curve}
 E_a: y^2=x^3+2a^2x^2+(a^4-4)x=x(x+a^2-2)(x+a^2+2).
\end{equation}
The paper identifies the section $P_a=(-a^2,2a)$ and the exceptional parameters
$0,\pm1$. It reports numerical evidence for the assertion that these are the
only integral torsion specialisations and leaves a proof open. We resolve
this particular assertion. The earlier preprint~\cite[Section 4]{hernandezpreprint}
stated infinite order under $a\ne1$ without a general proof; it is the explicit
all-integer assertion in the later journal article that is addressed here.

\begin{theorem}\label{thm:main}
For every $a\in\Z$, the curve $E_a$ is nonsingular and $P_a\in E_a(\Q)$.
With the point at infinity $\Opoint$ as origin,
\[
 \ord(P_a)=
 \begin{cases}
  2,& a=0,\\
  4,& a=1\ \text{or}\ a=-1,\\
  \infty,& \text{otherwise}.
 \end{cases}
\]
In particular, $P_a$ is torsion if and only if $a\in\{0,1,-1\}$.
\end{theorem}

We give a proof of the complete integer claim, not a finite verification.
The conclusion concerns the particular section and does not classify the
entire torsion subgroup, the exact Mordell--Weil rank, or the rational points
on the associated genus-three curves.

\section{Doubling the section}
The discriminant in the long Weierstrass model~\eqref{eq:curve} is
\[
 \Delta(E_a)=256(a^2-2)^2(a^2+2)^2.
\]
It is nonzero for integral $a$, since an integer square cannot be $2$ or
$-2$. Substitution gives $P_a\in E_a(\Q)$.

We recall the elementary tangent calculation for a curve
\begin{equation}\label{eq:generic}
 y^2=x(x^2+Ax+B).
\end{equation}
If $Q=(x,y)$ has $y\ne0$, its tangent slope and its double are given by
\begin{align}
 \ell&=\frac{3x^2+2Ax+B}{2y},\label{eq:slope}\\
 x(2Q)&=\ell^2-A-2x,\qquad
 y(2Q)=-\bigl(\ell(x(2Q)-x)+y\bigr).\label{eq:double}
\end{align}
These are the usual chord-and-tangent formulas for a Weierstrass curve
\cite[Chapter III, Section 2]{silverman}. In particular, expanding and
using~\eqref{eq:generic},
\begin{equation}\label{eq:duplication}
 x(2Q)=\frac{(x^2-B)^2}{4y^2}.
\end{equation}
Indeed,
\[
 (3x^2+2Ax+B)^2-(x^2-B)^2
    =4(A+2x)x(x^2+Ax+B)=4(A+2x)y^2.
\]

For $a\ne0$ the tangent slope at $P_a$ is $-1/a$, so
\begin{equation}\label{eq:doubleP}
 2P_a=\left(\frac1{a^2},\frac1{a^3}-a\right).
\end{equation}
When $a\ne0,\pm1$, the displayed $y$-coordinate is nonzero.
Applying~\eqref{eq:duplication} to~\eqref{eq:doubleP} with $A=2a^2$ and
$B=a^4-4$ yields
\begin{equation}\label{eq:fourth}
 x(4P_a)=\frac{\Lambda(a)^2}{4a^2(a^4-1)^2},
 \qquad \Lambda(a)=-a^8+4a^4+1.
\end{equation}
All denominators in these expressions are nonzero in their stated cases.

At $a=0$, the nonidentity point $P_0=(0,0)$ is of order $2$.
For $a=\pm1$, equation~\eqref{eq:doubleP} gives $2P_a=(1,0)$,
a nonidentity point of order $2$. Thus $P_a$ is of order $4$ in those two
cases. It remains to rule out finite order for the other integers.

\begin{remark}[Classical integrality shortcut]
The Nagell--Lutz theorem for a nonsingular monic integral cubic of the form
$y^2=x^3+Ax^2+Bx+C$ ensures integrality of the affine coordinates of its
rational torsion points~\cite[Section 2.5, p.~56]{silvertate}. Thus, for
$|a|>1$, equation~\eqref{eq:doubleP} already suffices: $x(2P_a)=1/a^2$
is not integral, so $2P_a$, and hence $P_a$, cannot be torsion.
The following self-contained denominator-growth proof supplies an explicit
constructive alternative suited to formal verification without invoking
Nagell--Lutz. The novelty claimed here is limited to resolving the stated
specialisation question and the accompanying verification, not the general
integrality criterion.
\end{remark}

\section{Denominator growth}
\begin{lemma}\label{lem:denom}
Let $A,B\in\Z$ and let $E$ be the nonsingular curve~\eqref{eq:generic}.
Suppose a rational point $Q$ has affine $x$-coordinate $s/t$, where
$s,t\in\Z$, $s$ is odd, and $t$ is nonzero and even.
Then $Q$ is of infinite order.
\end{lemma}
\begin{proof}
Put $H=s^2+Ast+Bt^2$. Both $s$ and $H$ are odd, hence nonzero. The curve
equation implies
\[
 y(Q)^2=\frac{sH}{t^3}\ne0.
\]
The tangent formula therefore applies. By~\eqref{eq:duplication}
\[
 x(2Q)=\frac{(s^2-Bt^2)^2}{4stH}.
\]
Define
\begin{equation}\label{eq:transition}
 s'=(s^2-Bt^2)^2,\qquad
 t'=4st(s^2+Ast+Bt^2).
\end{equation}
The integer $s'$ is odd, $t'$ is nonzero and even, and $2t$ divides $t'$.
Thus the same hypotheses hold at $2Q$. Cancellation of factors is not
required; the displayed fractions are allowed to be unreduced.

Iterating gives integer pairs $(s_i,t_i)$ for the actual points $[2^i]Q$,
with each $s_i$ odd, each $t_i\ne0$ even, and
$2t_i\mid t_j$ for every $j>i$. The last assertion follows by induction from
$2t_i\mid t_{i+1}$ and $t_k\mid t_{k+1}$.
If $i<j$ and the two $x$-coordinates were equal, writing $t_j=2t_i k$
and cross-multiplying gives
\[
 s_i t_j=s_jt_i\quad\Longrightarrow\quad s_j=2s_i k,
\]
because $t_i\ne0$. This contradicts the oddness of $s_j$.
Consequently all the points $[2^i]Q$ are distinct. A point of finite order
$N$ has at most $N$ distinct integer multiples, which is impossible here.
\end{proof}

\begin{lemma}\label{lem:initial}
For each $a\in\Z\setminus\{0,1,-1\}$, the fraction~\eqref{eq:fourth}
admits a representation $s/t$ with $s$ odd and $t$ nonzero and even.
\end{lemma}
\begin{proof}
If $a$ is even, $\Lambda(a)$ is odd, and we may take
\[
 s=\Lambda(a)^2,\qquad t=4a^2(a^4-1)^2.
\]
Otherwise $a$ is odd, so $a^4\equiv1\pmod{16}$. Write
$a^4=16d+1$ with $d\in\Z\setminus\{0\}$. Substituting into $\Lambda(a)$ gives
\[
 \Lambda(a)=4c,\qquad c=1+8d-64d^2,
\]
where $c$ is odd. Cancelling exactly $16$ in the numerator and denominator
of~\eqref{eq:fourth} gives
\[
 x(4P_a)=\frac{c^2}{64a^2d^2}.
\]
This has the required parity and nonzero denominator.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let $a\ne0,\pm1$ be an arbitrary integer. Equations~\eqref{eq:doubleP}
and~\eqref{eq:fourth} and Lemma~\ref{lem:initial} give an affine point
$4P_a$ satisfying the hypotheses of Lemma~\ref{lem:denom}, with
$A=2a^2$ and $B=a^4-4$. Hence $4P_a$ has infinite order.
A multiple of a torsion point is torsion, so $P_a$ itself has infinite
order. Together with the exceptional cases, this proves every assertion.
\end{proof}

\section{Formal verification}
The accompanying Lean 4 project implements the complete original integer
statement. It uses the actual affine nonsingular point type and additive elliptic
group law supplied by Mathlib~\cite{mathlib}, not an abstract recurrence assumed to
represent elliptic doubling. The Weierstrass coefficients are exactly
$(a_1,a_2,a_3,a_4,a_6)=(0,2a^2,0,a^4-4,0)$.

The arithmetic module proves odd numerator and even denominator
preservation, exact divisibility and injectivity of the rational
coordinate sequence. The group module derives the actual tangent
and duplication identities from Mathlib, proves that the arithmetic
iteration agrees with repeated doubling, and uses the finite-order
pigeonhole principle. The exceptional points are checked individually
by the same mathematical group law. Its final two theorems are
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
\texttt{hernandez\_original} & Exact orders and nonzero discriminant\\
\texttt{hernandez\_original\_torsion\_iff} & Original torsion equivalence\\
\bottomrule
\end{tabular}
\end{center}
In Lean, \texttt{addOrderOf} is zero for an element of infinite order.

The exact accompanying source was independently replayed in a fresh
standalone project using
Lean 4.19.0 and Mathlib revision
\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
A separate import under trust level zero checked the final theorem
statements, actual curve and point definitions, and their transitive
axiom dependencies. Both final theorems, and all eight selected
supporting lemmas, depend only on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
The clean build and independent import receipts accompany the source.
No finite-instance computation is used to discharge a universal
mathematical claim. This verified package is limited to the full
integer statement of Theorem~\ref{thm:main}.

\section*{Research and AI disclosure}
The mathematical argument, formalisation and manuscript were developed
with AI assistance under the research direction of Daniel Cahill.
The classical elliptic-curve group law and Nagell--Lutz theorem are not new
contributions.
The original assertion and its context are attributed to Hernandez.
The formalisation proves the specified statement in the pinned
environment; it does not establish publication priority or substitute
for independent scholarly peer review.

\end{document}